\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Smaller sorting networks for 23 input sizes},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks[1]
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\newcommand{\ind}{\mathbf 1}

\title{Smaller sorting networks for 23 input sizes}
\author{}
\date{\vspace{-1.5em}December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give smaller sorting networks at 23 widths between 100 and
524,288. At 128 inputs, changing two terminal blocks reduces the
size from 1,405 comparators to 1,403 and increases the depth from
29 to 30. A change of just two comparators in a square grid merger
recurs in much larger networks. At 524,288 inputs our construction
uses 43,850,475 comparators, saving 12,800 against a reconstruction
with earlier components. We give the lists in compact form.
Verification combines exhaustive tests on small diagrams with
proofs for periodic mergers and recursive square mergers.
\end{abstract}

\section{Introduction}

A comparator $(i,j)$ with $0\le i<j<n$ writes the smaller of two
keys to wire $i$ and the larger to wire $j$. The keys may come from
any totally ordered set. A network is a fixed list of comparators.
It sorts if the final keys are nondecreasing in wire order on every
input. Its size is the length of the list. Its depth is the number
of layers required when disjoint comparators may run in parallel
and the order on each wire is preserved. Let $S(n)$ be the minimum
size of a sorting network, with no depth constraint.

\begin{theorem}\label{th:main}
For every row of Table~\ref{tab:size}, the specified comparator
list sorts all inputs of the indicated width. Its size and depth
are the last two entries of that row. In particular, the penultimate
column gives upper bounds on $S(n)$.
\end{theorem}

Van Voorhis~\cite{VV} used grids to construct sorting networks.
Sorting the columns and then the rows leaves a restricted problem.
The rest of the network, called a \emph{grid merger}, need only
sort arrays ordered along both axes. Totomanov's SortForge~\cite{SF}
uses small mergers on parity classes, comparisons near the corners
and periodic merging. Ghaffar's Young Merge~\cite{YM} supplies
shorter square mergers and a recursive construction using pairs
of wires. These are our main starting points.

Our changes exploit the restrictions at two different scales.
For small arrays we specialize the merger to the shape, including
partly filled rows, and shorten several of its components. For
larger arrays we first compose known mergers, then change the
comparisons near the two ends of the \emph{combined} list. This
allows an edit to cross a boundary between components. Savings in a
small component multiply when the component is used on many
disjoint sets of wires.

We found the shorter end lists by local search. For a candidate
window we collected distinct unsorted words reaching it and tried
deletions and reinsertions of gates. Sampling helped to rank
candidates. The final check includes every required word, even
those already sorted at entry to the window.

\newpage
\begin{table}[t]
\centering
\caption{Sizes and depths. $D$ is depth. Each saving subtracts
our size from the size in the corresponding block. Rebuilt lists
use older components in the geometries studied here. A dash
denotes a depth left unspecified or a comparison not needed.}
\label{tab:size}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rcrrrrrrrr@{}}
\toprule
& & \multicolumn{3}{c}{Published} & \multicolumn{3}{c}{Rebuilt}
& \multicolumn{2}{c}{This work}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}\cmidrule(l){9-10}
$n$ & Ref. & Size & $D$ & Saved & Size & $D$ & Saved & Size & $D$\\
\midrule
100 & F & 1,035 & 32 & 4 & -- & -- & -- & 1,031 & 32 \\
112 & F & 1,201 & 33 & 4 & -- & -- & -- & 1,197 & 31 \\
128 & Y & 1,405 & 29 & 2 & -- & -- & -- & 1,403 & 30 \\
192 & F & 2,529 & 37 & 2 & -- & -- & -- & 2,527 & 40 \\
200 & F & 2,713 & 41 & 15 & -- & -- & -- & 2,698 & 40 \\
208 & F & 2,845 & 41 & 25 & -- & -- & -- & 2,820 & 42 \\
224 & F & 3,111 & 42 & 12 & -- & -- & -- & 3,099 & 39 \\
240 & F & 3,405 & 40 & 26 & -- & -- & -- & 3,379 & 42 \\
\addlinespace
512 & Y & 9,299 & 45 & 4 & -- & -- & -- & 9,295 & 45 \\
761 & F & 16,104 & 60 & 52 & 16,084 & 61 & 32 & 16,052 & 60 \\
768 & F & 16,221 & -- & 58 & 16,195 & 61 & 32 & 16,163 & 60 \\
1,024 & Y & 23,037 & 57 & 2 & -- & -- & -- & 23,035 & 61 \\
1,536 & F & 39,723 & -- & 70 & 39,717 & 74 & 64 & 39,653 & 73 \\
2,048 & Y & 55,963 & 70 & 46 & -- & -- & -- & 55,917 & 75 \\
3,072 & F & 95,341 & -- & 170 & 95,331 & 89 & 160 & 95,171 & 91 \\
4,096 & Y & 133,133 & 84 & 14 & -- & -- & -- & 133,119 & 90 \\
\addlinespace
8,192 & C & 315,279 & 96 & 662 & 314,647 & 96 & 30 & 314,617 & 105 \\
16,384 & C & 732,807 & 112 & 1,076 & 731,765 & 113 & 34 & 731,731 & 119 \\
32,768 & C & 1,684,495 & 127 & 580 & -- & -- & -- & 1,683,915 & 138 \\
65,536 & C & 3,833,927 & 145 & 128 & -- & -- & -- & 3,833,799 & 149 \\
131,072 & L & 8,716,431 & 161$^*$ & 1,280 & -- & -- & -- & 8,715,151 & 165 \\
262,144 & L & 19,638,983 & 178$^*$ & 22,610 & 19,617,397 & 185 & 1,024 & 19,616,373 & 193 \\
524,288 & L & 43,943,311 & -- & 92,836 & 43,863,275 & 206 & 12,800 & 43,850,475 & 215 \\
\bottomrule
\end{tabular}
\end{table}

\head{Comparison points.}
F denotes SortForge records~\cite{SF}. Y and C are the small
networks and the square series of Young Merge~\cite{YM,series}.
L denotes the explicit bounds in its formal source~\cite{formal}.
Stars mark depths measured from the associated generator. At
524,288 that generator itself gives a further intermediate result,
43,909,519 at depth 199, discussed in Section~\ref{sec:large}.
The table separates published bounds from eight tighter comparisons
we reconstruct below. These are comparisons with named sources,
without a claim of optimality or exhaustive priority.

\head{Proof outline.}
We verify 128 inputs directly, then give the finite tests for
other small arrays and line sorters. Periodic merging extends
these to tall rectangles. We prove the square recursion separately
before combining both methods for the last seven rows. All finite
steps have executable checks. No search procedure is part of the proof.

\newpage
\section{A change at each end of the merger}\label{sec:patch}

Number the wires $16r+c$ for $0\le r<8$ and $0\le c<16$.
First sort the sixteen columns in increasing order of $c$, using
19 comparators apiece. Then sort the eight rows in increasing order
of $r$, using 60 comparators apiece. These
$16\cdot19+8\cdot60=784$ comparators are unchanged from the
128-wire list in Young Merge. Call the remaining 621 comparators
of that list $G$.

\head{Separating the ends.}
For a set $I$ of output wires, scan $G$ backwards, starting with
$A=I$. Mark a comparator if both its wires belong to $A$. Otherwise,
remove both wires from $A$. A marked comparator is disjoint from
every later unmarked one, since any shared wire would already have
been removed. Thus the marked comparators may move to the end,
preserving order within the marked and unmarked lists. Apply this
operation first with $I=\{0,\ldots,24\}$, then to the remaining
unmarked list with $I=\{103,\ldots,127\}$. The two resulting ends
are disjoint. They have 55 comparators each, leaving a common list
$M$ of length 511 in front of them.

\head{The replacement.}
Write $P$ for the following 54 comparators, read left to right,
then top to bottom.
\begin{center}
\small
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}*{6}{c}@{}}
\toprule
$(6,20)$ & $(15,22)$ & $(3,17)$ & $(12,20)$ & $(14,20)$ & $(10,18)$\\
$(2,4)$ & $(1,16)$ & $(2,16)$ & $(7,18)$ & $(3,6)$ & $(9,17)$\\
$(4,8)$ & $(3,16)$ & $(17,24)$ & $(9,12)$ & $(13,20)$ & $(4,16)$\\
$(5,9)$ & $(13,17)$ & $(20,24)$ & $(5,16)$ & $(11,14)$ & $(14,18)$\\
$(15,18)$ & $(22,24)$ & $(7,11)$ & $(6,10)$ & $(8,16)$ & $(17,20)$\\
$(11,14)$ & $(9,16)$ & $(18,20)$ & $(12,16)$ & $(19,22)$ & $(6,8)$\\
$(5,6)$ & $(15,17)$ & $(13,16)$ & $(14,16)$ & $(7,10)$ & $(10,12)$\\
$(7,9)$ & $(7,8)$ & $(17,18)$ & $(19,20)$ & $(11,13)$ & $(15,16)$\\
$(21,24)$ & $(13,14)$ & $(11,12)$ & $(21,22)$ & $(9,10)$ & $(23,24)$\\
\bottomrule
\end{tabular}
\end{center}
Let $P^*$ replace each $(a,b)$ by $(127-b,127-a)$ in the same
order. Append $M,P,P^*$ to the original line sorters. The suffix
now costs $511+2\cdot54=619$. The two new ends receive restricted inputs.
The check below keeps all dependencies between them.

\subsection{Verification of the 128-input list}\label{sec:check}

\begin{lemma}\label{le:binary}
A network that sorts all binary words sorts keys from every
totally ordered set.
\end{lemma}
\begin{proof}
Suppose the final keys include $u>v$ in that order. Map every
key $x$ to $\ind_{\{x>v\}}$. This map commutes with minima and
maxima. Applying it at the input produces a binary inversion at
the same outputs.
\end{proof}

\begin{lemma}\label{le:shape}
After the two families of line sorts, the possible binary arrays
are exactly the arrays with row $r$ of the form $0^{z_r}1^{16-z_r}$,
where $16\ge z_0\ge\cdots\ge z_7\ge0$.
\end{lemma}
\begin{proof}
After the columns are sorted, each row is componentwise at most
the next, hence has at least as many zeros. Sorting the rows preserves
these counts. Conversely, every array of the stated form already
has both axes sorted and is fixed by every line comparator.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.5mm,y=-5.5mm]
\foreach \row/\zeros in {0/15,1/12,2/12,3/9,4/7,5/6,6/2,7/0}{
  \fill[black!13] (0,\row) rectangle (\zeros,\row+1);
  \node[anchor=east,font=\small] at (-.35,\row+.5) {$\zeros$};
}
\draw[black!38,thin] (0,0) grid[xstep=5.5mm,ystep=5.5mm] (16,8);
\draw[thin] (0,0) rectangle (16,8);
\draw[very thick] (16,0) -- (15,0) -- (15,1) -- (12,1)
 -- (12,3) -- (9,3) -- (9,4) -- (7,4) -- (7,5) -- (6,5)
 -- (6,6) -- (2,6) -- (2,7) -- (0,7) -- (0,8);
\node at (4.5,2.5) {$0$};
\node at (12.5,6.5) {$1$};
\end{tikzpicture}
\caption{One test for the merger. The eight labels count the
zeros in the shaded part of each row. The boundary has eight
vertical and sixteen horizontal unit steps.}\label{fig:test}
\end{figure}

Call such an array a diagram. Its boundary path, as in
Figure~\ref{fig:test}, gives $\binom{24}{8}=735471$ possibilities.
For a direct enumeration, write $D(h,c)$ for the diagrams with
$h$ remaining rows of width 16, the first having at most $c$
zeros. There is one empty diagram when $h=0$. Otherwise, for each
$z=0,\ldots,c$ prepend $0^z1^{16-z}$ to every member of $D(h-1,z)$.
The families are disjoint because their first rows differ.
Removing the first row proves exhaustiveness. Induction gives
$|D(h,c)|=\binom{h+c}h$.

\pagebreak[3]
\head{Exact parallel tests.}
The script \file{verify/short128.py} represents all tests on a wire
by one nonnegative integer. A bit position labels the same test on
every wire. A binary comparator acts by bitwise AND and OR on
its two integers. At the end, for each adjacent pair $X,Y$ it
checks $X\mathbin{\&}(\mathord{\sim}Y)=0$. This fails exactly
when some test has a one followed by a zero. Zero bits beyond
the test range in $X$ make the unbounded Python complement safe.

For a line of length $k$, let $T=2^k$. The integer for local
wire $i$ is
\[
  2^{2^i}\frac{2^T-1}{2^{2^i}+1}.
\]
Indeed, its bits from the low end repeat $2^i$ zeros and $2^i$
ones by the geometric sum formula. Thus test $j$ on that line is
the binary expansion of $j$, low bit first. The script maps both
endpoints of every comparator to indices in the specified line,
which also checks that no comparator leaves it.

For the merger, the script constructs $D(8,16)$ by the recursion
above. For each choice of $z$, the recursive call returns $k'$
tests on the remaining rows. Each new first-row integer is zero
or $2^{k'}-1$. Shifting the earlier integers left by $k'$ bits
and adjoining this block concatenates the tests without overlap.
The script checks the count at each nonempty call. It uses exact
integer operations throughout.

The line tests cover 256 words on each column and 65,536 on each
row. The last 619 gates pass all 735,471 diagram tests. By
Lemmas~\ref{le:binary} and~\ref{le:shape} this proves the 128-input
case. It also gives a direct check of the 621-gate reference suffix
when that list is used instead.

\head{Depth.}
For every list we initialize each wire time to zero.
At $(i,j)$ set both times to one plus the maximum of their previous
values. Both earlier histories are necessary and the indicated
layer is feasible, by induction. The maximum final time gives the
claimed depth. For the new list it is 30, one more than for the
reference list.

\section{Finite certificates for small arrays}

We use \emph{diagram} also for a general rectangular array ordered
along both axes. We allow a shorter last row. Pad its missing cells
on the right by ones. These cells remain ones under both sets of
line sorts, so deleting them gives exactly the intended operation.
Lemma~\ref{le:shape} applies with the additional upper bounds from
the row lengths.

\subsection{Sorting groups and joining them}

Take a subset of rows and a subset of columns, retaining the occupied
cells of their product. The induced array is still a diagram. We
use several disjoint groups of this kind, sorting each into its
own row-major order. Here and below \emph{join} means a network
that finishes the merge once the groups are sorted. To verify a
group list, traverse its cells in row-major order. A bit one at
column $c$ precludes a zero in any later cell at column $c$ or
farther right. Retain the least such $c$ and allow a zero precisely
when the column is strictly smaller. This condition enforces precisely the inequalities
between comparable cells, so the traversal covers every diagram.

After the group lists only their zero counts matter. For groups
formed by both coordinate parities we compute the set of joint
counts exactly. Start below the bottom row with length zero and
all totals zero. For row $i$ of active width $b_i$, extend a state
$(u,v)$ by each $t$ with $u\le t\le b_i$, forming
\[
  \left(t,\ v+\sum_{0\le j<t} e_{q(i,j)}\right),
\]
where $e_q$ is the unit vector of group $q$. Retain distinct states.
Induction upwards shows that every state comes from a legal suffix
of rows and every such suffix is represented. Discard the last
length at the top. For each resulting vector the checker writes
the corresponding sorted group words and runs the join.

For groups indexed just by row modulo $g$, we may instead add the
contributions of the columns independently. A column of length $b$
contributes
\[
  \bigl(\lfloor(z+g-1-j)/g\rfloor\bigr)_{0\le j<g}
       \quad(0\le z\le b).
\]
Taking all possible sums covers every diagram, even without
enforcing the order between column heights. Each test is again a
test of full output order.

\head{Six direct lists.}
At 100 and 112 use width eight, number cell $(i,j)$ by
$16\lfloor i/2\rfloor+2j+(i\bmod2)$, and give the last four
cells at 100 consecutive numbers from 96. Group by row parity.
For the other rows of Table~\ref{tab:small} use width sixteen,
ordinary row-major numbering and $q=(i\bmod2)+2(j\bmod2)$.
The two short final rows, at 100 and 200, have lengths four
and eight respectively. All within-group lists are given in
increasing group order.

\begin{table}[ht]
\centering
\caption{Direct lists. The last two columns count the input
words tested on each group and on the final join. With four groups
the indicated pair of group counts occurs twice.}\label{tab:small}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & Columns & Rows & Groups & Join & Group tests & Join tests\\
\midrule
100&336&233&$174+143$&145&6,315 / 3,003&431\\
112&408&266&$181+181$&161&6,435 / 6,435&477\\
192&624&720&$2(143+143)$&611&3,003 / 3,003&12,495\\
200&672&739&$2(174+143)$&653&6,315 / 3,003&14,814\\
208&720&780&$2(181+143)$&672&6,435 / 3,003&15,064\\
240&896&900&$2(219+181)$&783&12,870 / 6,435&21,276\\
\bottomrule
\end{tabular}
\end{table}

For example, at 200 inputs, eight columns have 13 cells and
eight have 12. The first two costs are $8(45+39)$ and
$12\cdot60+19$. The two groups with 52 cells need different
mergers from those with 48. The join sees exactly 14,814 possible
combinations, far fewer than the product of the four ranges.

\subsection{Changing both ends}

The following observation makes it inexpensive to verify local
changes even for large grids. A layout $p$ on an $H\times m$
rectangle is reversible if
$p(H-1-i,m-1-j)=Hm-1-p(i,j)$. Reflection of a list replaces
$(a,b)$ by $(Hm-1-b,Hm-1-a)$ without changing the order of gates.
Reversing the wires and complementing the bits commutes with
this change. It takes diagrams to diagrams in a reversible layout.

\begin{lemma}\label{le:ends}
Let a correct grid merger in a reversible layout consist of a
body followed by disjoint end lists on the first and last $w$
wires, with $2w\le Hm$. Replace either or both end lists on the
same wires. It suffices to check equality of the old and new low
outputs on diagrams of fewer than $w$ zeros and the corresponding
reflected test for the high outputs.
\end{lemma}
\begin{proof}
With at least $w$ zeros, all the first $w$ outputs must be zero
in the old merger. Those wires already contain $w$ zeros directly
after the body, since their end list preserves their total. Every
replacement therefore leaves them unchanged. Reflecting proves
the other end. Each end sees the same body output independently
of the other change.
\end{proof}

We use the backwards scan of Section~\ref{sec:patch} on both
versions and require the remaining bodies to agree. For each end
we enumerate every weakly decreasing sequence of positive parts
at most $m$, of length at most $H$ and sum below $w$, including
the empty sequence. Padding with zeros gives exactly the required
diagrams. We run the body and compare every bit in the two
candidate outputs of that end.

\subsection{Three base mergers}

On $h$ rows of width 16, for $h=12,14,16$, use the layout
\[
 p_h(i,j)=32\lfloor i/2\rfloor+4\lfloor j/2\rfloor+q(i,j).
\]
At $h=12$ use $q$ from the direct 192-input list. Otherwise
$q=2(i\bmod2)+(j\bmod2)$. Each group occupies the wires $4t+q$
in order of rank $t$. For $h=12$ use four copies of the 143-gate
merger in ascending group order. For the others take descending
order and reflect the group list for $q<2$ at $h=14$ and $q<3$
at $h=16$. Reflection is valid by the same diagram symmetry.
Table~\ref{tab:base} gives the tests before any final edit.

\begin{table}[ht]
\centering
\caption{Merger costs exclude line sorting. The join at $h=16$
already includes the first Young Merge corner change.}\label{tab:base}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$h$ & Per group & Diagrams & Join & Joint vectors & Before & After\\
\midrule
12&143&3,003&611&12,495&1,183&1,183\\
14&181&6,435&723&18,138&1,447&1,443\\
16&219&12,870&835&24,968&1,711&1,705\\
\bottomrule
\end{tabular}
\end{table}

For 224 inputs change 111 gates to 109 per end, taking $w=41$
and testing 150,450 diagrams per end. This gives
$16\cdot51+14\cdot60+1443=3099$. At 256 inputs we reuse
Ghaffar's second change, from 98 to 95 at $w=37$, with 82,632
tests per end. Including line sorts yields $32\cdot60+1705=3625$.
We make no improvement claim at 256. Unlike the 192-input
sorter, the 12-row base merger is used with interleaved groups.

\subsection{Auxiliary line sorters}\label{sec:lines}

We check all $2^\ell$ words on each distinct unrestricted line
list of length $\ell\le24$ used at the leaves. For larger auxiliary
lines, including lists from the small-network tables~\cite{DH,SF},
we use the following reductions.

\head{32 and 48.}
Scan forwards, taking a comparator into a prefix if both endpoints
are in the same aligned block of 16 and neither has occurred in
the remaining list so far. Each selected comparator commutes past
all skipped ones before it. Run each block prefix on every word
and retain the distinct outputs. The block images have 42 elements
each at 32 and 45 each at 48. Test the suffix on their entire
Cartesian product, of size 1,764 or 91,125.

\head{64.}
Within each consecutive four wires compare first at distance one
and then at distance two, using all disjoint pairs at each step.
The first bit is now below both middle bits and the last above
them, in the weak order. The next 128 gates apply the same 32
comparators to each of the four lanes of length 16. Comparators
are monotone in their two inputs, so the lane inequalities
persist. Each lane has 185 possible images on arbitrary inputs.
For every pair $a,b$ of middle images, allow every first image
contained in $a\cap b$ and every last image containing $a\cup b$,
identifying a word with its set of ones. These 9,780,875 tests
cover all possible suffix inputs. Byte padding in the packed test
adds only all-zero words.

\head{96 and the earlier 192.}
Use $g=2,4$ respectively on $12g$ rows of width four, numbering
by $4g\lfloor i/g\rfloor+gj+(i\bmod g)$. Sort the columns with
120 or 346 gates each. In each row class modulo $g$, sort the
twelve rows with 60 gates in total and use 133 gates to merge the
resulting diagram. There are $\binom{16}4=1820$ diagrams per
class. The independent column sums give 235 or 1,610 inputs to
the 93- or 373-gate final join. The totals are 959 and 2,529.
The latter is used only in a reconstructed comparison.

\section{Tall rectangles}\label{sec:tall}

\subsection{Periodic merging}

Let $F(g,m)$ merge $g$ interleaved sorted columns on $M$ rows.
Their zero counts are nonincreasing and the largest exceeds the
smallest by at most $m=2^r$. We use $M\ge m$. The following
periodic rules are based on Van Voorhis and SortForge~\cite{VV,SF}.

For $g=2$ take $s=m/2,m/4,\ldots,1$ in succession. At each step
compare $(2i+1,2(i+s))$ for $0\le i<M-s$. If the counts are
$a\ge b$ with $a-b\le 2s$, exactly the indices $b\le i<a-s$
exchange bits. They extend the zero prefix of the second column
and shorten that of the first. Both remain sorted and the gap is
now between zero and $s$. The last step gives global order. The
cost is $rM-m+1$.

For $g=4$ use the ordered templates
\[
\begin{aligned}
 B_2 &= ((2,4),(3,5),(1,2),(3,4)),\\
 B_4 &= ((2,8),(3,9),(1,4),(3,6),(3,8),(2,4),(3,5),(3,4)).
\end{aligned}
\]
A pair $(x,4a+y)$ with $0\le y<4$ at scale $s$ means all gates
$(4i+x,4(i+as)+y)$ in increasing $i$ where defined. At scale one,
$B_b$ handles gap at most $b$. Indeed, remove leading all-zero rows
and trailing all-one rows. Gates meeting those rows are idle and
the remaining pattern is translation invariant. At most $b$ rows
remain, so pad with ones to $b$ rows and test the nonincreasing
count vectors in $[0,b]^4$. The 15 and 70 tests succeed.

At input gap at most $bs$, rows in one residue class modulo $s$
have column counts of range at most $b$ and in the same weak order.
Hence $B_b$ at scale $s$ sorts each class. The totals of these
classes are nonincreasing with range at most four, since each
original column contributes range at most one. In column $j$ a
class of total $z$ now has $\lceil(z-j)/4\rceil$ zeros. For fixed
$j$ these counts are nonincreasing with range at most one across
classes, so interleaving gives a sorted column. Within each class
the column counts are nonincreasing with range at most one, giving
range at most $s$ in the full array.

Starting at gap bound $m$, divide it by four as long as possible,
applying $B_4$ at the new bound each time. If the remaining bound is two, use
$B_2$ at scale one. This gives a sorted word. Each $B_4$ costs
$8M-11s$ and the final $B_2$, when present, costs $4M-3$, by
summing the row offsets.

\subsection{Splitting by row residue}

For a base layout $p$ with $h$ rows and $m$ columns, use $hk$
rows with numbering
\begin{equation}\label{eq:layout}
 p^{(k)}(i,j)=k\,p(\lfloor i/k\rfloor,j)+(i\bmod k).
\end{equation}
These layouts increase along both axes and inherit reversibility.
When $k>1$ choose $g=2$ for $k=2,8$ and $g=4$ for $k=4,16$.
The rows in residue $u$ modulo $g$ give a diagram on the layout
for $k/g$, embedded by $a\mapsto ga+u$. This follows directly
from~\eqref{eq:layout}. Run the smaller merger in each residue.
Each of the $m$ original columns contributes nonincreasing zero
counts of range at most one to the $g$ classes. Hence $F(g,m)$
finishes the merge. We apply further edits only after this argument
has established a correct list.

\head{Sixteen-row base.}
Use $p_{16}$ with the 1,705-gate base. At each step take the
already edited child lists and apply Lemma~\ref{le:ends} to the
combined merger as in Table~\ref{tab:tall}. If $A(u)$ denotes
the cost of the specified line sorter, add $16A(16k)+16kA(16)$.
Here $A(16),A(32),A(64),A(128),A(256)$ are $60,185,521,1403,3625$,
respectively. For example, at 2,048 inputs the result is
$16\cdot1403+128\cdot60+25789=55917$.

\begin{table}[ht]
\centering
\caption{Edits for $16k$ rows of width 16. Test counts and
replacement lengths are per end.}\label{tab:tall}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & $w$ & Tests & Old & New & Final merger\\
\midrule
2&25&7,218&49&47&4,415\\
4&17&915&31&30&10,859\\
8&29&17,842&66&61&25,789\\
16&29&17,842&71&68&59,759\\
\bottomrule
\end{tabular}
\end{table}

\head{Twelve-row base.}
Use $p_{12}$ with the 1,183-gate base, at $k=4,8,16$.
For $k=4$ isolate the terminal part on 33 wires. Move $(1,16)$
to its start, move $(2,32)$ immediately before $(16,32)$ and
delete $(2,16)$. Apply the reflected edit at the other end.
These moves are part of the proposed replacement. Equality follows
from 41,365 tests per end by Lemma~\ref{le:ends}, changing 87
gates to 86.

For $k=8$ delete $(1,16),(1,8)$ and insert $(1,64)$ immediately
before the first $(4,64)$. For $k=16$ delete $(1,16),(1,4)$ and
insert $(1,32)$ just before the first $(16,32)$. Repeat on the
reflected list and reflect back. At each low edit the verifier
checks that wire 1 only receives minima and that deleting all
gates on that wire leaves identical lists. If the second row
contains a zero, its first cell, wire 1, is zero throughout.
All affected gates are then idle. Otherwise only the first row
can contain zeros. The checker compares the complete outputs for
all 17 lengths of that row. Reversibility covers the opposite end.

The resulting mergers cost 7,747, 18,549 and 43,219, respectively.
Adding $16A(12k)+12k\cdot60$, with line costs 346, 959 and
2,527, gives the entries at 768, 1,536 and 3,072. For the rebuilt
columns use the earlier 145-gate quarter in place of 143 and the
earlier 192-input list of Section~\ref{sec:lines}. We repeat the
edits and all tests with those components. The savings are $8k$ at each width,
with a further $16\cdot2$ at $k=16$.

\head{Deleting seven inputs.}
In each 768-input list fix the inputs
$256,264,272,280,288,320,368$ to a sentinel larger than every
real key. A gate meeting a sentinel has a known routing, sending
a lone real value to the low port. Delete such gates and carry the
real wire names through. At a gate on two real values emit the
gate on their names in increasing order and give the minimum port
the smaller name. Induction tracks the exact values at all real
ports, irrespective of the comparisons. In each case the final
real names are $0,\ldots,760$ in order and 111 gates disappear.
This proves both entries at 761.

\section{Recursive squares}\label{sec:square}

The following packet join and its 24-wire modification are due
to Ghaffar~\cite{series}. We give the argument to specify exactly
what the finite verification assumes. Our change comes after the
join is composed with the four quarter mergers.

Use row-major order on a square of side $2d=2^r$ for $5\le r\le8$.
Sort each parity group $q=2(i\bmod2)+(j\bmod2)$ recursively in
its own row-major order. For the base of side 16 we convert the
1,705-gate list by giving port $p_{16}(i,j)$ the name $16i+j$.
As in the seven-wire deletion, always compare current names in
increasing order and track the two output names. The checker
finds the identity at the end. The resulting list therefore
merges diagrams in the required layout.

\subsection{Bounds at the corners}

Let $z_q$ count zeros in the four groups and
$\Delta=z_0-z_1-z_2+z_3$. The parity bounds used in
SortForge~\cite{SF} give
\begin{equation}\label{eq:corner}
\begin{gathered}
0\le z_0-z_1,\ z_0-z_2,\ z_1-z_3,\ z_2-z_3\le d,\\
\binom{|\Delta|}{2}\le\min(z_3,d^2-z_0).
\end{gathered}
\end{equation}
Indeed, the four differences sum contributions of zero or one
along rows or columns of one parity. Pair adjacent rows with
$a\ge b$ zeros respectively. Each pair contributes $(a\bmod2)-(b\bmod2)$
to $\Delta$. Choose $|\Delta|$ pairs contributing its sign.
In each chosen pair $a>b$, and successive chosen values of $b$
strictly decrease, since the earlier $b$ dominates the next $a$.
They all have the same parity. Their contributions $\lfloor b/2\rfloor$
to $z_3$ are therefore distinct nonnegative integers. This gives
the first triangular bound, and rotation with complementation gives
the other.

\subsection{A two-lane invariant}

Call wires $2a,2a+1$ packet $a$. At spacing $s$ dividing $d$, fix
$0\le j<s$ and consider the packets $ts+j$ in increasing $t$.
There are $M=2d^2/s$ packets in the group. Its first and second
entries form two lanes. For each parity class the packet index
of its element of rank $u$ is congruent to $u$ modulo $s$, since
the row offsets are multiples of $d$. Thus its initial contribution
and two useful totals are
\[
 h_q=\left\lfloor\frac{z_q+s-1-j}{s}\right\rfloor,\qquad
 V=\sum_q h_q,\qquad P=h_0-h_1-h_2+h_3.
\]
Earlier stages use only multiples of $s$ as packet distances, so
$V$ is conserved. $P$ always refers to the initial counts.
Write $H$ for the number of zeros in the first lane minus that
in the second.

\begin{lemma}\label{le:packets}
After spacing $s$ both lanes are sorted and $H=V\bmod2$ except
possibly in either of the following cases.
\[
   H=2,\ |P|=2
    \qquad\text{or}\qquad
   H=-1,\ |P|\text{ odd and at least }3 .
\]
In either exception $|\Delta|\le s(|P|-1)$.
\end{lemma}

\begin{proof}
At $s=d$ compare $(2a+1,2(a+d))$ for every $a\ge0$ in range.
The four classes occur in order $0,1,2,3$ repeated within each
group. Subtracting the least $h_q$ discards full blocks of zeros.
By~\eqref{eq:corner} each of the four adjacent differences of the
counts is zero or one, leaving only
$0000,1000,1100,1010,1110,2110$ as residual count vectors.
The only needed exchanges, in local wire numbers, are $(1,2)$
for $1010$ and $(3,4)$ for $2110$. The comparison step performs
them and gives the ordinary case.

For $s=d/2,d/4,\ldots,1$ use the following layers within each group.
The index $t$ below ranges from zero through $M-2$.
\begin{enumerate}
\item For odd $t$, compare packets $t,t+1$ lane by lane.
\item Compare the second entry of $t$ to the first of $t+1$.
For even $t$ omit this gate when $s=2$ and $t=0$, or when
$s\ge4$ and either $t\le s-2$ or $(t=s,\ j<s/2)$. Make the same
omissions for the reflected indices $(M-2-t,s-1-j)$.
\end{enumerate}
The two child groups at spacing $2s$ with indices $j,j+s$ are
interleaved in this order. Denote their totals by $X,Y$ and use
subscripts $X,Y$ for their signed counts and skews. The difference
in each of the four initial counts is zero or one. With two
positive and two negative signs this implies
\begin{equation}\label{eq:diff}
 |P_X-P_Y|\le X-Y\le4-|P_X-P_Y|,\quad
 P=P_X+P_Y,\quad |P|<|\Delta|/s+2 .
\end{equation}
The last bound uses $j-s<z_q-sh_q\le j$.

If one child is exceptional, let $p$ be its absolute signed count
and $q$ the other's. Then $q\ge p-2$, and their signs cannot be
strictly opposite. Thus $p+q=|P|<2p$ by~\eqref{eq:diff} and the
exceptional child's bound on $|\Delta|$. Consequently $q=p-2$
or $p-1$ and the other child is ordinary, since otherwise the
same argument gives $p<q$.

In all cases $|H_X-H_Y|\le|P_X-P_Y|$. For two ordinary children
use $V\equiv P\pmod2$ in each child. For $p=2$ the other skew is
0 or 1 respectively, and for odd $p$ it is 1 or 0 respectively.
The differences of the counts in corresponding lanes are
$(X-Y\pm(H_X-H_Y))/2$, each in $\{0,1,2\}$. Hence layer one
sorts each interleaved lane. For difference two it removes the
sole inversion, between the second child's first one and the
first child's last zero.

Let $L,R$ count the zeros in the two lanes after layer one.
Then $h=L-R=H_X+H_Y$ is between $-1$ and 3. Without omissions,
layer two exchanges exactly for $R\le t\le L-2$. Both lanes stay
sorted and the skew becomes $h$ if $h\le1$ and $2-h$ otherwise.
This is the ordinary case except when a child is exceptional and
$q=p-1$. Then $h$ is 3 or $-1$, the new skew is $-1$, and
$|P|=2p-1$. The child's bound $|\Delta|\le2s(p-1)$ suffices.

Suppose a gate to be omitted would exchange. Reflection and
complementation preserve the rule, so consider a low omission.
Then $h\ge2$ and $V=L+R\le2t+3$. We show $z_3<s(s+1)/2$.
\begin{itemize}
\item For $s\ge4$ and $t\le s-2$ we have $Y\le s-1$. The smallest
child count is that of class 3. Applying its floor formula gives
$z_3\le2s\lfloor Y/4\rfloor+j+s\le s^2/2-1$, as $4\mid s$.
\item For $s\ge4$, $t=s$ and $j<s/2$, we have $X\le s+3$ by
$X-Y\le4$, so $z_3\le2s\lfloor X/4\rfloor+j<s(s+1)/2$.
\item For $s=2,t=0$ we have $X\le3$, hence $z_3\le j\le1$.
\end{itemize}
It follows from~\eqref{eq:corner} that $|\Delta|\le s$, so
$|P|\le2$. This excludes $h=3$ and forces $h=2$. The only possible
exchange is omitted and both lanes remain sorted. With an exceptional
child we must have $p=2,q=0$. Otherwise $X,Y$ are odd and
$X+Y=2(t+1)\equiv2\pmod4$. Thus $X-Y$ is 0 or 4, giving
$P_X=P_Y$ by~\eqref{eq:diff}. They are odd, so $|P|=2$ in either
case. This proves the invariant.
\end{proof}

At $s=1$ we have $P=\Delta$, contradicting the last inequality
of Lemma~\ref{le:packets} in either exceptional case. The two
sorted lanes therefore interleave to a sorted word.

\subsection{The 24-wire change and the new square edit}

In the last three spacings collect the gates with lower endpoint
below 16 at spacings four and two, or below 15 at spacing one.
Collect their counterparts at the high end too. The checker verifies
that they commute to the front of these three spacings by crossing
only disjoint gates. There are 40 per end. Young Merge replaces
each 40 by 36. We check equality on the entire 24-wire interface.

After spacing eight, for $w<24$ let $j=\lfloor w/2\rfloor\bmod8$
and $i=2\lfloor w/16\rfloor+(w\bmod2)$. The bit on $w$ is
$[V(8,j)\le i]$. Indeed, if $V\ge5$, both lanes have at least
two zeros by the invariant. If $V\le4$, we show $|P|\le1$, so
the ordinary case applies. If $h_3>0$, all counts are one.
Otherwise $z_3\le j$ and~\eqref{eq:corner} implies
$z_0\le z_1+z_2+1$ since $\binom{x}{2}\ge x-1$.
Using $z_i\le8h_i+j$ and $j+1\le8$ gives $h_0\le h_1+h_2+1$.
Also $P\le-2$ would require both $h_1,h_2\ge2$ and hence
$h_0\ge2$, which is impossible.

If $z_0\ge32$, every $V(8,j)\ge4$ and the 24 bits are zero.
Otherwise enumerate $0\le z_3\le z_1,z_2\le z_0<32$ subject
to $\binom{|\Delta|}2\le z_3$. These 39,036 possibilities yield
237 distinct words, including zero. On every one the old and
new gates give identical words. The preceding layers respect
reversal with complementation, so reflected high inputs are
covered as well. We check both lists separately.

The initial layer costs $2d^2-d$ and each full subsequent spacing
costs $4d^2-3s$. The omissions remove $s^2+s$ gates at each
$s\ge4$ below $d$ and four at $s=2$. Subtracting eight more for
the two replacements gives the join cost
\[
 J_r=(r-7/12)4^r-5\cdot2^{r-1}+1/3 .
\]
At side 32 the four quarter mergers and the join cost
$4\cdot1705+4443=11263$. We change a terminal list of 76 to
75 at each end of this composite merger. Lemma~\ref{le:ends}
uses $w=33$ and 43,820 diagrams per end. The new square merger
therefore costs $G_5=11261$. With no further changes,
\[
 G_r=4G_{r-1}+J_r\quad(6\le r\le8),\qquad
 (G_6,G_7,G_8)=(67071,373095,1977799).
\]
The saving over the earlier recursion is $2\cdot4^{r-5}$ for
each $5\le r\le8$.

\section{The last seven widths}\label{sec:large}

For each pair
\[
 (m,k)=(32,8),(64,4),(128,2),(256,1),(256,2),(256,4),(256,8)
\]
in turn, use $mk$ rows and $m$ columns. In~\eqref{eq:layout}
use the row-major base $p(i,j)=mi+j$. Sort columns and rows for
$mA(mk)+mkA(m)$ gates. Use the square merger for $k=1$ and the
row residue recursion of Section~\ref{sec:tall} otherwise, with
the further edits of Table~\ref{tab:wide}. The $32$-column case
uses the edited $k=4$ list twice. In the $256$-column case we
serialize all $k$ disjoint square mergers in increasing residue
order before joining. At $k=8$ the two four-way merges on the
even and odd positions then precede the final two-way merge.
This merely commutes disjoint lists.

\begin{table}[ht]
\centering
\caption{Additional changes after a periodic merge. All use
Lemma~\ref{le:ends}. Tests and lengths are per end.}\label{tab:wide}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$m$ & $k$ & $w$ & Tests & Old & New & Final merger\\
\midrule
32 &4&21&2,714&42&40&65,407\\
32 &8&33&43,820&84&81&151,257\\
64 &4&33&43,820&85&84&366,355\\
128&2&33&43,820&74&72&860,747\\
\bottomrule
\end{tabular}
\end{table}

\head{Reconstructed comparisons.}
Use the same dimensions with $G_5=11263$, no changes from
Tables~\ref{tab:tall} and~\ref{tab:wide}, and the 1,405-gate
sorter at 128. Keep the Young Merge base at 256. For example, at
8,192 the prior merger constructed this way has size
\[
 8\cdot11263+2(20\cdot1024-113)+5\cdot4096-31=151287 .
\]
With $32\cdot3625+256\cdot185$ axis comparisons we get 314,647,
already 632 below the published 315,279. Our 151,257-gate merger
saves 30 more. At 65,536 the new count is
$512\cdot3625+1977799=3833799$.

For 524,288, three earlier figures are relevant. The bound
43,943,311 in~\cite{formal} uses 23,103 for a 1,024-input sorter.
The generator in~\cite{series} uses 23,037, saving $512\cdot66$
and giving 43,909,519. Our comparison with the same rectangular
layout instead uses 256 columns of length 2,048 and 2,048 rows
of length 256. With older components it gives 43,863,275.
The two $F(4,256)$ steps each use 65,536 rows, followed by
$F(2,256)$ on 262,144 rows. Their costs do not change. We save
$256\cdot46$ in column sorting and $8\cdot128$ in square merging,
a total of 12,800. The depth increases from 206 to 215.

\begin{proof}[Proof of Theorem~\ref{th:main}]
The finite checks certify the line sorters and base mergers.
Every restriction to a parity subgrid or row class gives a diagram.
The periodic rule and Lemma~\ref{le:packets} justify the two
recursions, and each replacement preserves its specified outputs
on the full incoming family. Thus every constructed merger sorts
the outputs of its line sorts. The deletion argument handles 761
separately. Lemma~\ref{le:binary} extends the result to all keys.
The replay below matches the lists gate for gate, checks all
endpoints and counts the gates and layers of Table~\ref{tab:size}.
\end{proof}

\section{Reproduction and limitations}

From the project directory, using Python 3.9 or later with its
standard library, run
\begin{verbatim}
python3 -B -S verify/replay.py
python3 -B -S verify/replay.py --baseline
\end{verbatim}
The first checks all 23 new lists and the second the eight rebuilt
comparisons. The small JSON lists and the arrays in \file{data/}
are part of the specification. The generator expands these into
a sequence, while \file{finite.py} and \file{structures.py}
implement the finite proofs and a separate expansion of the proved
construction. The replay compares pairs in order through the end
of both streams. Digests in \file{lists.txt} and
\file{reconstructed.txt} identify the data independently of text
formatting. The proof uses exact equality of pairs.

For a single list, for instance, run
\begin{verbatim}
python3 -B -S verify/generate.py 8192 > pairs.txt
\end{verbatim}
The optional \texttt{-{}-binary} format uses two unsigned little-endian
32-bit integers per comparator, without a header.
The separate \file{verify/short128.py} suffices to verify the
128-input list directly.

\subsection*{Verification cost and scope}
On $T$ packed tests a list of $L$ gates needs $L$ pairs of bitwise
operations on $T$-bit integers, apart from the input and output
checks. Evaluating it on $n$ wires needs $n$ current words and
a constant number of temporaries. To form the joint vectors a
row with $s$ incoming states admits at most $s(b_i+1)$ extensions.
After expansion, comparing and measuring a stream takes linear
time in the list length and $n$ wire times. The implementations
also retain reusable lists, finite test sets and intermediate
mergers. The largest new stream is 350,803,800 bytes in binary.
The checks need no storage for all expanded lists together.

For comparison, the direct 128-input check makes the equivalent of
\[
304\cdot256+480\cdot65536+619\cdot735471=486791653
\]
scalar comparator applications. It needs only 1,403 pairs of bitwise
operations on the packed inputs. At the other extreme the 524,288-input
check streams 43,850,475 pairs. Its feasible running time depends on
using the recursive proof instead of enumerating all diagrams of
the largest rectangle.

These are finite computer-assisted upper bounds. The scripts and
the mathematical proofs are intended for joint inspection. They
do not establish minimal size or minimum depth. In particular the
depth increases at several widths, and we draw no asymptotic
conclusion from the table.


\begin{thebibliography}{9}
\bibitem{VV}
D.~C.~Van Voorhis,
\href{https://doi.org/10.1145/1500175.1500347}{An economical
construction for sorting networks}, \emph{AFIPS National Computer
Conference}, 1974, 921--927.

\bibitem{DH}
B.~Dobbelaere,
\href{https://github.com/bertdobbelaere/SorterHunter/blob/9b1b79ba22746e79b4d3b95e0f0df19e3431f264/sorting_networks_extended.html}{List of sorting networks, extended table},
SorterHunter, revision \file{9b1b79ba2274}, consulted December 2026.

\bibitem{SF}
A.~Totomanov, SortForge,
\href{https://github.com/sortforge/sortforge/blob/ee56ffc54d3c01e831dd446a7a3c6887c7933ec9/records/sorting/README.md}{sorting records} and
\href{https://github.com/sortforge/sortforge/tree/ee56ffc54d3c01e831dd446a7a3c6887c7933ec9/records/sorting}{network files},
\href{https://github.com/sortforge/sortforge/blob/ee56ffc54d3c01e831dd446a7a3c6887c7933ec9/paper/terminal_caps.tex}{terminal comparisons} and
\href{https://github.com/sortforge/sortforge/blob/ee56ffc54d3c01e831dd446a7a3c6887c7933ec9/paper/periodic_merge.tex}{periodic merging}.
Revision \file{ee56ffc54d3c}, December 2026.

\bibitem{YM}
S.~A.~Ghaffar,
\href{https://doi.org/10.5281/zenodo.25304469}{Young Merge:
Optimal $4\times4$ mergers and smaller sorting networks},
v1.0.0, December 2026.
\href{https://github.com/Syed-ghaffar/young-merge/blob/49c62d67e1736aeb998a0eb6917d4d989a1a2550/sorting/README.md}{Small networks},
revision \file{49c62d67e173}.

\bibitem{series}
S.~A.~Ghaffar, Young Merge, same revision,
\href{https://github.com/Syed-ghaffar/young-merge/blob/49c62d67e1736aeb998a0eb6917d4d989a1a2550/series/README.md}{large networks},
\href{https://github.com/Syed-ghaffar/young-merge/blob/49c62d67e1736aeb998a0eb6917d4d989a1a2550/series/corners.py}{generator},
\href{https://github.com/Syed-ghaffar/young-merge/blob/49c62d67e1736aeb998a0eb6917d4d989a1a2550/series/PROOF.md}{packet invariant} and
\href{https://github.com/Syed-ghaffar/young-merge/blob/49c62d67e1736aeb998a0eb6917d4d989a1a2550/series/FINITE.md}{finite verification}.
Section~\ref{sec:square} adapts the argument under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
with a different finite test and the additional square edit.

\bibitem{formal}
S.~A.~Ghaffar, Young Merge, same revision,
\href{https://github.com/Syed-ghaffar/young-merge/blob/49c62d67e1736aeb998a0eb6917d4d989a1a2550/compact_lean/Secondary.lean}{secondary-term proof},
bounds \file{h17}, \file{h18}, \file{h19} and component \file{h10}.
\end{thebibliography}
\end{document}